\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={Learning Curves and the Worst-Case Error of Additive Data Attribution},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\emp}{\varnothing}
\newcommand{\I}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\ep}{\varepsilon}
\DeclareMathOperator{\Bin}{Bin}
\setlist{itemsep=3pt,topsep=4pt}
\title{\vspace{-2.7em}Learning Curves and the Worst-Case Error\\of Additive Data Attribution}
\author{Ryan Saklad}
\date{December 2026\vspace{-.7em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
Give each training record a score. For every subset, predict the performance after
retraining by adding the scores and one common constant. How much can the mean
performance at each subset size tell us about the largest prediction error?
Let $\delta$ be the least uniform error of fitting a line to this learning curve.
Averaging gives a lower bound of $\delta$ for any scores.
For a submodular performance function, Shapley values with an explicit intercept
have error at most $2\delta$ on every subset.
With their own shifted intercept, marginal gains in any one ordering have error
at most $4\delta$, with a sharp improvement for each finite ground set.
Both universal factors are optimal.
The upper bounds need only the endpoints and the mean at the middle size or sizes.
For submodular performance and independent inclusion at rate $0<p<1$,
the population least-squares fit with intercept has sharp factor $2/\min(p,1-p)$.
The results allow negative marginal gains. Without submodularity even a constant
learning curve can conceal a large uniform error.
\end{abstract}

\section{A guarantee for all subsets}\label{sec:main}

Suppose a model learns a fact whenever the training data contain either of
two copies of it. How should we score the copies? The Shapley value
\cite{shapley,ghorbani,jia} gives each half a point. The total credit for the pair
is right, yet a single copy suffices to earn a whole point. Adding $1/4$
to the sum predicts $1/4,3/4,5/4$ for zero, one and two copies.
This error of $1/4$ is optimal: any affine predictor assigns the same total
to the two singletons as to the empty set and the pair, while the true totals
are $2$ and $1$. Equivalently, it is the two-variable case of degree-one
uniform approximation of a Boolean disjunction; see the approximate
inclusion--exclusion problem of Linial and Nisan~\cite{linialnisan} and the
dual bounds of Bun and Thaler~\cite{bt}.

For a large training set, the same question involves exponentially many
possible retrainings. A natural summary is the learning curve obtained by
averaging at each sample size. This averaging discards the identities of
the records. Our main result shows that, under diminishing returns,
the curve still determines the smallest possible worst error within a factor
of two. It also gives an intercept for the Shapley values that reaches this
guarantee. The two-copy example, embedded among irrelevant records, will
show why one cannot improve the factor.

\paragraph{Setting.}
Write $U$ for a set of $n\ge2$ records and $g:2^U\to\R$ for the quantity to
predict. For instance, $g(A)$ can be the expected accuracy after training on
$A$, averaging over the training seed. A record may be a block of examples.
A fixed set of data used in every run can be included implicitly in $g$.
All our statements concern set functions, with no training model assumed.
For $n\le1$ every such function is affine.

Write $a(A)=\sum_{i\in A}a_i$. Define the best uniform error over all scores and
intercepts, the learning curve and its distance to a line by
\[
 E(g)=\min_{a,c}\max_{A\subseteq U}|g(A)-c-a(A)|,\qquad
 G(s)=\binom ns^{-1}\sum_{|A|=s}g(A),\qquad
 \delta=\min_{b,t}\max_{0\le s\le n}|G(s)-b-ts|.
\]
Sizes are always integers. The minima exist by finite dimensionality.
The gap above the chord, and its sum at the two central sizes, are
\[
 D_s=G(s)-(1-s/n)G(0)-(s/n)G(n),\quad
 m=\lfloor n/2\rfloor,\qquad B=D_m+D_{n-m}.
\]
For even $n$, $B=2G(n/2)-G(0)-G(n)$. We call $B$ the bend.
For any $X\subseteq U$ and $i\notin X$, put
$\Delta_i g(X)=g(X\cup\{i\})-g(X)$. Submodularity means
\[
 X\subseteq Y,\quad i\notin Y
 \quad\Longrightarrow\quad
 \Delta_i g(Y)\le\Delta_i g(X).
\]
This condition concerns every marginal gain. It allows a record to hurt.

For a permutation $\pi$ of $U$, let $a^\pi_i$ be the gain of $i$ over its
predecessors in $\pi$, and let $\phi_i=\E_\pi a^\pi_i$ for a uniform permutation.
Thus $\phi$ is the Shapley value of the normalized game $g-g(\emp)$.
For scores $a$ write $e_a(A)=g(A)-g(\emp)-a(A)$.

\begin{theorem}[Uniform error from the learning curve]\label{thm:curve}
Every $g$ satisfies $\delta\le E(g)$ and $|B|\le4\delta$.
If $g$ is submodular, then for every $A\subseteq U$ and every ordering $\pi$,
\begin{equation}\label{eq:main}
 0\le e_\phi(A)\le B,\qquad
 0\le e_{a^\pi}(A)\le C_n B,\qquad
 C_n=\frac{n(n-1)}{2m(n-m)}<2.
\end{equation}
In particular,
\[
 \delta\ \le\ E(g)\ \le\
 \max_A|g(A)-g(\emp)-B/2-\phi(A)|\ \le\ B/2\ \le\ 2\delta .
\]
For a single ordering the intercept $g(\emp)+C_nB/2$ gives error at most
$2C_n\delta$. The constant $2C_n$ is sharp for every $n$, even if one can
choose the ordering and then choose any intercept. The constants $2$ for
the optimum $E(g)$ and $4$ for one ordering are sharp uniformly in $n$.
\end{theorem}

Still assuming submodularity, suppose only one interior size $s$ is available.
The same argument gives
\begin{equation}\label{eq:one}
 0\le e_\phi(A)\le\frac{n}{\min(s,n-s)}D_s,\qquad
 0\le e_{a^\pi}(A)\le\frac{n(n-1)}{s(n-s)}D_s .
\end{equation}
The endpoints are needed to form $D_s$. These are guarantees for the true
scores and true means. They do not recover the scores from those means.

\paragraph{What the guarantee buys.}
For submodular $g$, consider any nonempty family of feasible training sets,
for instance those meeting a budget or a set of quotas. If $T$ maximizes
$\phi(T)$ over that family and $S$ maximizes $g(S)$, then
\[
 g(S)-g(T)=\phi(S)-\phi(T)+e_\phi(S)-e_\phi(T)\le B.
\]
With a single order the analogous loss is at most $C_nB$.
Ranking for selection and uniformly accurate prediction are distinct objectives.
Wang et al.~\cite[Theorem~6]{wang} give a sufficient condition for exact
selection at every size. Chi et al.~\cite[Theorem~4.4]{chi} give a multiplicative
guarantee under monotonicity, normalization and a bound on curvature.
Here the loss is additive and measured in units of the original performance.

\paragraph{Relation to earlier bounds.}
Li et al.~\cite[Eq.~4]{li} optimize $E(g)$ directly, as the
$\ell_\infty$ case of their family of attribution methods. Earlier
Chebyshev formulations for games include Charnes et al.~\cite{charnes}.
Our question is how to bound this optimum from a few averages and how well
specific scores perform.

The one-sided inequality $e_{a^\pi}\ge0$ is the classical marginal-vector
property for convex games, with signs reversed \cite{core}. For a submodular
$g$, set
\[
 h(A)=g(A)+g(U\setminus A)-g(U)-g(\emp).
\]
Schulz and Uhan \cite[Theorem~2.1 and Section~4]{schulz} use
the same complementary pair to bound both errors by $h(A)$ for an
efficient additive minorant of a normalized submodular profit game.
Their goal is approximation of the least core. Nagarajan et al.\
\cite[Definition~4 and Theorem~2]{nagarajan} compare semivalues and least-core
credits for a contextual distractor, a player whose marginal is negative
in the full context. They assume its mean marginal is nonincreasing in context size.
Feige, Feldman and Talgam-Cohen \cite[Proposition~2.12]{fft} bound
errors by the global defect through a complement argument. For a submodular function this defect is $\max_A h(A)$.
Indeed the loss from joining disjoint sets increases as either is enlarged,
and a general submodular slack is at most the disjoint slack obtained by
removing the intersection from one of the sets. The function $h$ is itself
symmetric, nonnegative and submodular, so the random-set theorem of Feige,
Mirrokni and Vondr\'ak \cite[Theorem~2.1]{fmv} already controls its maximum
by twice its uniform mean. Conditioning their two-block argument on sample
counts gives the sharp finite factor in~\eqref{eq:main}.
The Shapley step is different. The complement argument bounds the \emph{sum}
$e_\phi(A)+e_\phi(U\setminus A)=h(A)$. We bound the individual error by $B$
through a swap in a random permutation.

In the broader theory of nearly additive set functions, a bound on every
disjoint-pair defect yields uniform approximation by a finitely additive
measure \cite{kr,ho}. Here we use submodularity to replace that collection of
defect bounds by a few mean values. In training-data attribution, influence
functions \cite{koh} approximate local retraining linearly, though in deep
networks they can diverge from actual leave-one-out retraining and instead
track a proximal response \cite{bae}. Predicting retraining across arbitrary
subsets is central to datamodels \cite{ilyas}. Game-theoretic valuations extend
Data Shapley \cite{ghorbani,jia} through Beta-weighted size distributions
\cite{kwon} and Banzhaf weights \cite{wangjia}; Lin et al.~\cite{lin} study
average marginal effects, while Saunshi et al.~\cite{saunshi} characterize the
population squared-error fit by a biased Fourier expansion.
Section~\ref{sec:fits} bounds its largest error over all subsets and proves the
exact dependence on the keep rate.

\section{Proof of the uniform bounds}\label{sec:proof}

\subsection{What averaging preserves}

A uniform $s$-set contains each record with probability $s/n$. Thus the mean
signed error of any predictor $c+a(A)$ on that slice is
\[
 G(s)-c-\frac{s}{n}a(U).
\]
Some error on the slice has at least this magnitude. Minimizing over predictors
gives $\delta\le E(g)$. This is the degree-one case of Minsky--Papert
symmetrization \cite{mp}, as stated in \cite[Lemma~3.2]{beals}. For a function of size alone, equality
holds by giving every record the slope of the best line.
Subtracting a line preserves $B$, which is the sum of two curve values minus
the two endpoints. Subtract a best line to get $|B|\le4\delta$.

For a submodular $g$, $G$ is concave on the size grid. Indeed, the mean gain at
step $j$ of a uniform permutation is $G(j)-G(j-1)$. Adding the record in
position $j+1$ one step earlier can only increase that record's gain.
Exchanging the positions preserves the uniform law. Consequently
$D_s$ is concave, nonnegative, and zero at both endpoints. In this case
\begin{equation}\label{eq:chord}
 \delta=\tfrac12\max_s D_s .
\end{equation}
To see this, an affine fit within $\ep$ of the curve is within $\ep$ of its
chord, by comparison at the two endpoints. Hence $D_s\le2\ep$. Conversely,
shifting the chord up by half the maximum gap attains this error.
For $s\le m$, concavity gives $D_j\le(j/s)D_s$ for $j=m,n-m$ and $s>0$.
Reflecting the sizes treats $s\ge n-m$. In particular
\begin{equation}\label{eq:onebend}
 \min(s,n-s) B\le nD_s\qquad(0<s<n).
\end{equation}

\subsection{The individual Shapley error}

A permutation proof gives a version that tolerates some failure of diminishing
returns. Say $g$ satisfies the marginal inequalities with slack $\eta\ge0$ if
$\Delta_i g(Y)\le\Delta_i g(X)+\eta$ whenever $X\subseteq Y$ and $i\notin Y$.
This is a bound for arbitrary nested pairs, including pairs many steps apart.

\begin{lemma}[Swapping two positions]\label{lem:swap}
Under the marginal inequalities with slack $\eta$,
\[
 -|A|\eta\le e_\phi(A)\le B+m\eta \qquad(A\subseteq U).
\]
For every order, $-|A|\eta\le e_{a^\pi}(A)\le h(A)+|U\setminus A|\eta$.
\end{lemma}

\begin{proof}
In any order, restrict the list to the members of $A$. Their gains on the full
list are at most their restricted gains plus $\eta$ each. The restricted gains
sum to $g(A)-g(\emp)$. This gives both lower bounds, after averaging for $\phi$.
The full list gives $a^\pi(U)=g(U)-g(\emp)$, so
$e_{a^\pi}(A)+e_{a^\pi}(U\setminus A)=h(A)$. Applying the lower bound to the
complement proves the upper bound for one order.

For the sharper bound on $\phi$, take a uniform permutation with prefixes $P_j$
and write $d_j=g(P_j)-g(P_{j-1})$. Denote the expected contributions at position
$j$ from members and nonmembers of $A$ by
\[
 \alpha_j=\E[\I{\pi_j\in A}d_j],\qquad
 \beta_j=\E[\I{\pi_j\notin A}d_j].
\]
Then $\sum_j\alpha_j=\phi(A)$ and $\alpha_j+\beta_j=G(j)-G(j-1)$.
Start with $A$ and move toward a random half by considering
\[
 Z_t=(A\cap P_{n-t})\cup((U\setminus A)\cap P_t),
 \qquad t=0,\ldots,m .
\]
At each step a late member of $A$ may leave, and an early nonmember may enter.
We claim that for $0\le t<m$,
\begin{equation}\label{eq:step}
 \E[g(Z_t)-g(Z_{t+1})]\le\alpha_{t+1}-\beta_{n-t}+\eta .
\end{equation}

To prove this, let $x=\pi_{t+1}$ and $y=\pi_{n-t}$, and put
\[
 W=(A\cap P_{n-t-1})\cup((U\setminus A)\cap P_t).
\]
The set $Z_t$ is $W$ with $y$ added if $y\in A$, and $Z_{t+1}$ is $W$ with $x$
added if $x\notin A$. Exchange the two positions and use primes for the new
prefixes and gains. If $y\in A$, then $P'_t\subseteq W$ and $y\notin W$,
so $\Delta_y g(W)\le d'_{t+1}+\eta$. If $x\notin A$, then
$W\subseteq P'_{n-t-1}$ and $x\notin P'_{n-t-1}$, so
$\Delta_x g(W)\ge d'_{n-t}-\eta$.
The exchanged permutation is uniform. The two slack terms have total mean
$\eta$ because $\Prb(y\in A)+\Prb(x\notin A)=1$. This proves~\eqref{eq:step}.

When $n$ is even, $Z_m=P_m$. When $n$ is odd, $Z_m$ also includes the middle
record if it is in $A$. Hence
\[
 \E g(Z_m)=G(m)+\sum_{j=m+1}^{n-m}\alpha_j .
\]
The sum is empty for even $n$. Telescoping~\eqref{eq:step} from $Z_0=A$ gives
\begin{align*}
 g(A)
 &\le G(m)+\sum_{j=1}^{n-m}\alpha_j-\sum_{j=n-m+1}^n\beta_j+m\eta\\
 &= G(m)+\phi(A)-G(n)+G(n-m)+m\eta\\
 &= g(\emp)+\phi(A)+B+m\eta .\qedhere
\end{align*}
\end{proof}

Setting $\eta=0$ proves the Shapley bound in~\eqref{eq:main}.
Equation~\eqref{eq:onebend} gives the first inequality in~\eqref{eq:one}.

\subsection{An exact bound for one ordering}

\begin{lemma}[A fixed-size sample]\label{lem:slice}
For every submodular $g$, every $A\subseteq U$ and every $s$,
\[
 D_s\ge \frac{s(n-s)}{n(n-1)} h(A).
\]
\end{lemma}

\begin{proof}
This is the two-block interpolation of Feige et al.~\cite[Lemmas~2.2--2.3]{fmv},
applied conditionally. Write $A^c=U\setminus A$. The cases $A=\emp,U$ follow
from $D_s\ge0$. Otherwise take a uniform $s$-set $R$. Given the two counts
$|R\cap A|$ and $|R\cap A^c|$, the two parts are independent uniform subsets
of their respective sizes. Write $u=|R\cap A|/|A|$ and $v=|R\cap A^c|/|A^c|$.
With the second part fixed, the mean over the first is bounded below by
chord interpolation between the empty and full first block. The restrictions
to one block are submodular, so we can repeat this step on the second block.
We obtain
\[
 \E[g(R)\mid u,v]\ \ge\
 (1-u)(1-v)g(\emp)+u(1-v)g(A)+(1-u)v g(A^c)+uvg(U).
\]
We have $\E u=\E v=s/n$. For any fixed member of $A$ and member of $A^c$,
the probability of sampling both is $s(s-1)/(n(n-1))$. Averaging these pairs
gives $\E[uv]$ equal to the same quantity. Substitution and subtraction of the
chord give the result.
\end{proof}

Lemma~\ref{lem:swap} at $\eta=0$ gives $0\le e_{a^\pi}(A)\le h(A)$.
This proves the second inequality in~\eqref{eq:one}.
Applying Lemma~\ref{lem:slice} at $s=m,n-m$ gives $h(A)\le C_n B$.
Centering the two error intervals in~\eqref{eq:main} gives the claimed
intercepts.

\paragraph{Sharpness.}
Take distinct $x,y\in U$ and $g(A)=\I{A\cap\{x,y\}\ne\emp}$.
The other $n-2$ records are irrelevant. Counting gives
\[
 G(s)=\frac{s}{n}+\frac{s(n-s)}{n(n-1)},\qquad
 \delta=\frac{m(n-m)}{2n(n-1)},\qquad B=4\delta .
\]
The distance follows from~\eqref{eq:chord}. For $A=\{x\}$, $h(A)=1$ and
Lemma~\ref{lem:slice} is an equality at every size.
The opening example still gives $E(g)=1/4=C_n\delta$, since the other
scores may be set to zero. In every order, the later copy receives zero.
The empty set and the singleton containing that copy have identical predictions
and differ by one in performance. The best intercept therefore gives error
at least $1/2=2C_n\delta$. The upper bound attains it.
Finally $C_n$ tends to two. This completes the proof of Theorem~\ref{thm:curve}.

\section{The population least-squares fit}\label{sec:fits}

Let $0<p<1$ and form $R$ by keeping each record independently with probability
$p$. The predictor $\widehat g_p(A)=c_p+a_p(A)$ minimizes
$\E[(g(R)-c-a(R))^2]$ over all scores and intercepts. Here we retain the
intercept chosen by least squares. Define
\[
 K_p=\E g(R)-(1-p)g(\emp)-p g(U),\qquad q_p=\min(p,1-p).
\]
Thus $K_p$ uses the endpoints and the same sampling law as the fit.

\begin{theorem}[Error on every subset]\label{thm:fit}
For submodular $g$, $0\le K_p\le2\delta$ and
\[
 -\frac{K_p}{q_p}\le g(A)-\widehat g_p(A)\le K_p
 \qquad(A\subseteq U).
\]
In particular the largest absolute error is at most $2\delta/q_p$.
For every fixed $p$ this factor is best possible uniformly in $n$.
\end{theorem}

If training introduces additional randomness, the same population fit
results from using a fresh run at each draw of $R$, provided the responses
have finite second moments. The expected squared loss then gains only
the mean conditional variance, independent of the predictor.

The smallest universal factor in this family is four, attained at $p=1/2$.
At this rate the scores are Banzhaf values
\cite{banzhaf,hammer,wangjia}. Wang and Jia \cite[Theorem~4.6]{wangjia}
also identify this choice as optimal for a different objective, the safety
margin of a semivalue against noise in the utility.
The theorem concerns the unpenalized population fit. At one fixed subset size
the design is singular, and a finite or penalized regression requires its own
analysis.

\subsection{Proof of Theorem~\ref{thm:fit}}

\paragraph{The coefficients.}
The centered membership indicators $\I{i\in R}-p$ are mutually orthogonal
and orthogonal to constants, with variance $p(1-p)>0$. Consequently the
fit is unique. Its coefficients are
\begin{align*}
 a_{p,i}&=\E[g(R)\mid i\in R]-\E[g(R)\mid i\notin R]
          =\E[\Delta_i g(R\setminus\{i\})],\\
 c_p&=\E g(R)-p\,a_p(U).
\end{align*}
These are the familiar weighted Banzhaf coefficients. See the pseudo-Boolean
approximation results of Hammer and Holzman \cite{hammer}, Ding et al.\
\cite{ding}, and Marichal and Mathonet \cite[Theorems~1 and~10]{marichal},
as well as Lin et al.~\cite[Proposition~3.2]{lin} and
Saunshi et al.~\cite[Theorem~2.2]{saunshi}
for the data-attribution formulations.

\paragraph{The upper and lower errors.}
Conditionally on its size, $R$ is uniform, so $K_p=\E D_{|R|}$.
By~\eqref{eq:chord} this lies in $[0,2\delta]$. Let $r=g-\widehat g_p$.
Subtracting an affine function preserves both submodularity and $K_p$.
Orthogonality gives
\[
 \E r(R)=\E r(R\cup\{i\})=\E r(R\setminus\{i\})=0
 \qquad(i\in U).
\]
Here independence gives the conditional laws upon forcing one coordinate.
Adding a fixed set $A$ one record at a time, each successive gain is no larger
than the gain of just that record on $R$. Removing the records successively,
each loss is at least the loss of that record alone. Taking expectations yields
\begin{equation}\label{eq:forced}
 \E r(R\cup A)\le0,\qquad \E r(R\setminus A)\le0.
\end{equation}
In particular $r(U),r(\emp)\le0$.

Chord interpolation in the remaining records, as in Lemma~\ref{lem:slice},
now gives
\[
 (1-p)r(A)+p\,r(U)\le\E r(A\cup R)\le0,\qquad
 (1-p)r(\emp)+p\,r(A)\le\E r(A\cap R)\le0.
\]
Adding gives $r(A)\le-(1-p)r(\emp)-p\,r(U)=K_p$.
For the opposite side use submodularity twice, writing $A^c=U\setminus A$,
\begin{align*}
 r(A)+r(R\cup A^c)&\ge r(U)+r(A\cap R),\\
 r(A\cap R)+r(R\setminus A)&\ge r(R)+r(\emp).
\end{align*}
These are the usual union--intersection inequalities, obtained by adding
the elements of one difference successively. Sum and take means.
Equation~\eqref{eq:forced} implies
$r(A)\ge r(U)+r(\emp)\ge-K_p/q_p$, where the last step uses both endpoint
signs. Together with $(1-p)r(A)+p\,r(U)\le0$ and $r(U),r(\emp)\le0$, this
also gives the guarantee with the baseline intercept $g(\emp)$,
\[
 -K_p/p\le e_{a_p}(A)=r(A)-r(\emp)\le K_p/(1-p).
\]

\paragraph{Why the dependence on $p$ is necessary.}
Suppose first $p\le1/2$. For large $n$ put
$k=\lceil pn+n^{2/3}\rceil<n$ and $g(A)=\min(|A|,k)$. Then $g$ is submodular
and~\eqref{eq:chord} gives $\delta=k(1-k/n)/2$.
Every score is $\Prb(\Bin(n-1,p)<k)$, which tends to one by Chebyshev's
inequality since the distance to the mean is at least $n^{2/3}$.
Also $\E g(R)/n\to p$, since $|R|/n\to p$ in mean absolute deviation and
$k/n\to p$. Hence
\[
 \frac{\widehat g_p(U)}n
 =\frac{\E g(R)}n+(1-p)\frac{a_p(U)}n\longrightarrow1,\qquad
 \frac{|\widehat g_p(U)-g(U)|}{\delta}\longrightarrow\frac{2}{p}.
\]
For $p>1/2$ take the preceding example at $1-p$ and replace $g(A)$ by
$g(U\setminus A)$. This preserves submodularity, reverses the curve, and
carries the least-squares problem to keep rate $p$. Performance may be
rescaled into $[0,1]$ without changing the ratio.

\section{Limits and uses of a curve}\label{sec:limits}

\subsection{A flat curve and cancellation}

\begin{example}[Two pairs]\label{ex:flat}
Take four distinct records $x,y,z,w$. Let
\[
 g(A)=\I{A\cap\{x,y\}\ne\emp}-\I{A\cap\{z,w\}\ne\emp}.
\]
By exchangeability $G(s)=0$ for all $s$. Yet $E(g)=1/2$.
Consider the sets $\{x\}$, $\{y,z,w\}$, $\{z\}$ and $\{x,y,w\}$.
Their respective values are $1,0,-1,0$.
Adding the first two predictions and subtracting the last two cancels every
affine predictor. The true contrast is two. For equality take the difference
of the two predictors from the opening example, giving scores $1/2$ for $x,y$,
$-1/2$ for $z,w$ and zero for all other scores and the intercept.
\end{example}

Hu et al.~\cite[Section~3.2]{hu} study cancellation in the influence of
groups in linear regression. Here opposite curvatures cancel in every slice
mean. If the summands can be observed separately, their individual bends
still give a guarantee.

\begin{corollary}[A mean of test questions]\label{cor:mean}
Suppose $g$ is the average of a nonempty finite family $g_j$, and for each $j$
either $g_j$ or $-g_j$ is submodular. Let $\overline B$ be the mean of
$|B(g_j)|$. Then
\[
 \max_A|e_\phi(A)-B(g)/2|\le\overline B/2,\qquad
 \max_A|e_{a^\pi}(A)-B(g)|\le\overline B .
\]
\end{corollary}
\begin{proof}
Apply~\eqref{eq:main} to each summand with the appropriate sign, using
$C_n\le2$ for a common ordering. Scores, intercepts and signed bends commute
with averaging. The triangle inequality gives both claims.
\end{proof}

\subsection{Can a monotone calibration repair the scores?}

A monotone transformation of an additive function forms a useful class for
data selection \cite{wang}. Han et al.~\cite[Assumption~2 and Theorem~IV-A.1]{han}
study how replicating a player changes the total credit assigned to its
copies under submodularity. Bai and Zhi \cite[Lemma~1 and Theorem~2]{bai} analyze context-dependent
marginals and selection under equal modes. Tian et al.~\cite{tian} aggregate
separate Shapley vectors nonlinearly. For a single vector there is an exact
obstruction even if one chooses its entries and the whole calibration function
together.

\begin{proposition}[Pairs of copies]\label{prop:top}
Suppose $M$ is a positive even integer, $U$ consists of two copies of each of
$M$ facts, and $g(A)$ is the fraction of facts represented in $A$.
Then
\[
 \min_{\substack{a\in\R^U,\ F:\R\to\R\\ F\ {\rm nondecreasing}}}
 \max_{A\subseteq U}|g(A)-F(a(A))|=\tfrac14.
\]
\end{proposition}
\begin{proof}
Let $T$ contain the cheaper copy of every fact, with ties arbitrary.
Let $R$ contain both copies of the $M/2$ facts with largest total scores.
Then $a(T)\le a(U)/2\le a(R)$, while $g(T)=1$ and $g(R)=1/2$.
A nondecreasing $F$ must err by at least $1/4$ on one of the two sets.
The affine function $F(t)=1/4+t/(2M)$ and unit scores attain this bound
by averaging the opening example over facts.
\end{proof}

\subsection{Reading a table of accuracies}

Three sizes already give a lower bound without submodularity.
For $s_1<s_2<s_3$ put $\lambda=(s_2-s_1)/(s_3-s_1)$. Then
\begin{equation}\label{eq:three}
 E(g)\ge \tfrac12\big|G(s_2)-(1-\lambda)G(s_1)-\lambda G(s_3)\big|.
\end{equation}
The contrast annihilates every line and its absolute coefficients sum to two.
This proof also bounds the error if only those three sizes matter. If each
of the three reported means differs from the true mean by at most $\ep$,
the right side computed from the reports can overstate the lower bound by
at most $\ep$.

For a numerical illustration, Ilyas et al.~\cite[Table~D.3]{ilyas} report the
following accuracies on CIFAR-10, in percent.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Fraction retained & $0.10$ & $0.20$ & $0.50$ & $0.75$ & $1.00$\\
Accuracy & $71.60$ & $81.62$ & $89.61$ & $91.77$ & $93.00$\\
\bottomrule
\end{tabular}
\end{center}
Using the displayed numbers at fractions $0.10,0.50,1.00$ gives
$4.249\ldots$ percentage points in~\eqref{eq:three}. Using $0.50,0.75,1.00$
gives $0.2325$ points. If one also assumes a zero-data accuracy of $10\%$,
the fractions $0,0.20,1.00$ give $27.51$ points.
These are plug-in calculations. The table supplies no simultaneous error
bound for the means. In particular a small value from three sizes cannot
certify accuracy on all larger sizes. The figures concern accuracy, while
the original datamodels in \cite{ilyas} also study individual margins.

The Linear Datamodeling Score \cite[Definition~2.4]{park} measures rank
correlation on one size, and Vary et al.~\cite{vary} study how to estimate it.
Even exact agreement in levels at size $s_0$ leaves a freedom.
Adding $u$ to every coefficient and subtracting $s_0u$ from the intercept
preserves every prediction there and changes the prediction at size $s$
by $(s-s_0)u$. The endpoints in~\eqref{eq:one} remove this ambiguity.
Neither a good fit at one size nor a concave mean curve verifies the
marginal inequalities on individual subsets.

\section{Scope and formal verification}\label{sec:scope}

The bounds concern prediction of $g$ on every set. Estimating the curve,
the scores, or the departure from submodularity is a separate statistical
problem. An archived CausalSmith run~\cite{panel} asks which individual
Shapley credits are compatible with only part of a monotone submodular response
table in co-adoption panels. Our guarantees take the table
as given. One ordering requires values on a chain of $n+1$ sets. Computing
the exact permutation average can be much more demanding. Where decisions
concern a particular fixed pool of data, one can replace $g(A)$ throughout
by $g(C\cup A)$ on the remaining records for that fixed pool $C$. The
restricted curve has to be evaluated for that pool.

The Lean~4 proofs cover the slice lower bound, the Shapley and single-order
inequalities, the swap with slack, fixed-size overlap, the Bernoulli fit and
its sharpness, the two-copy and cancellation examples, averaging across
questions, and the calibration obstruction. The formal statements quantify
over every affine line within a specified error of the curve. Taking a best
line gives the formulation with $\delta$ used here. The finite-size
sharpness calculation combines the formal overlap equality with the
two-copy errors. The displayed minimizations, elementary consequences for
selection and noisy means, and the numerical illustration are presented in
the text. The formal proof of least-squares sharpness uses finite witnesses
at every smaller factor, while the proof above uses a sequence.

Saklad~\cite{whichstep} studies how to divide credit among the actions
of a single run. The two analyses share definitions and auxiliary
results for Shapley values. Independently keeping or redrawing each
input also gives the model in~\cite[Eq.~1]{quillien}. Related formal
proofs treat the axiomatic characterization of the Shapley value
\cite[Theorem~2.3]{ramos}, the core of convex games
\cite{paperlib,tauceti} and Banzhaf values \cite{tauceti}.

\paragraph{Use of AI.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed
most of the mathematical arguments, Lean proofs, numerical checks,
literature review, verification and writing under the
author's direction.

\end{document}